\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.82in,textheight=8.78in,centering,headsep=19pt]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Monodromy and algebraicity of rational diagonals},pdfauthor={Anthony Andiles},pdfsubject={Variations of mixed Hodge structure and differential equations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[theorem]{Example}
\newtheorem{rem}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\V}{\mathbb V}
\newcommand{\U}{\mathbb U}
\newcommand{\T}{\mathbb T}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\s}{\mathfrak s}
\newcommand{\rr}{\mathfrak r}
\newcommand{\cR}{\mathcal R}
\newcommand{\cO}{\mathcal O}
\newcommand{\z}{\mathbf z}
\newcommand{\uvar}{\mathbf u}
\newcommand{\dd}{\mathrm d}
\newcommand{\limt}{\mathrm{lim}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Diag}{\operatorname{Diag}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title[Monodromy of rational diagonals]{Monodromy and algebraicity of rational diagonals}
\author{Anthony Andiles}
\date{January 2, 2027}
\thanks{ORCID \href{https://orcid.org/0009-0006-5700-0935}{0009-0006-5700-0935}. An AI use declaration appears before the references.}
\subjclass[2020]{Primary 14D07, 34M35}
\keywords{Rational diagonals, local monodromy, limiting mixed Hodge structures, algebraicity}
\begin{document}
\begin{abstract}
Let $f$ be a nonzero diagonal of a rational function regular at the origin.
For the minimal linear differential equation of $f$, we prove that the
largest Jordan block of local monodromy anywhere on the projective line
occurs at the origin for the eigenvalue one. Its size is one if and only
if $f$ is algebraic. The proof identifies the integration torus with a
class of limiting type $(0,0)$ and bounds the weights needed to realize
the solution space in terms of this block size. We also prove that every
relation given by a rational constant term along an ordinary trajectory
of a rational differential system holds on its Zariski closure as a germ.
In particular, a rational diagonal admitting an ordinary realization
at the origin, even in a nonlinear system, is algebraic.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $R\in\C(x_0,\ldots,x_d)$ be regular at zero and let
\[
 f(t)=\Diag R(t)=\sum_{n\geq 0}[x_0^n\cdots x_d^n]R\,t^n\ne0 .
\]
The series $f$ is holomorphic at zero. Continuation around a distant
singularity may change its behavior at zero. For example,
the series $\sum_{n\geq0}\binom{2n}{n}^2t^n$ returns from a circuit about
$1/16$ with a logarithm at zero. We show that this phenomenon detects every
transcendental rational diagonal.

Let $L_f$ denote the monic homogeneous linear operator of least order over
$\C(t)$ annihilating $f$. Write $A$ for its space of solutions at a nonsingular
base point close to zero. This operator exists and is regular singular.
For $a\in\PP^1(\C)$ let $T_a$ denote local monodromy on $A$, with paths
understood. Put
\[
 b_a(\lambda)=\text{size of the largest Jordan block of $T_a$ at $\lambda$},
 \qquad b_a=\max_\lambda b_a(\lambda),
\]
using zero for a missing eigenvalue. The marked branch $f$ is fixed by $T_0$.
Thus $b_0(1)\geq 1$.

\begin{theorem}\label{thm:local}
For every nonzero rational diagonal as above,
\begin{equation}\label{main}
                   \max_{a\in\PP^1(\C)} b_a=b_0(1).
\end{equation}
Moreover $f$ is algebraic over $\C(t)$ if and only if $b_0(1)=1$.
If $A$ is irreducible under monodromy and $r=b_0(1)-1$, then
\begin{equation}\label{chain}
                f\in (T_0-1)^r A_{0,1},
\end{equation}
where $A_{0,1}$ is the generalized $1$-eigenspace of $T_0$.
\end{theorem}

In a Frobenius basis the largest logarithm power for a given eigenvalue
is one less than its largest block size. Thus the largest power anywhere
occurs at zero with integral exponent. In the irreducible case the leading
logarithmic coefficient can be taken to be the original series, up to
scale. Indeed, on the generalized $1$-eigenspace the operator $T_0-1$
takes the finite difference under $\log t\mapsto\log t+2\pi i$.
Its $r$-th power extracts $r!(2\pi i)^r$ times the coefficient of
$(\log t)^r$. No irreducibility or self-duality enters
\eqref{main}. The algebraicity assertion requires more than the equality of
block sizes. Even a regular singular equation with finite local monodromy
at every point can have infinite global monodromy.

\subsection{Arithmetic motivation}
For a globally bounded D-finite series in $\Q[[t]]$, Bostan, Salvy and
Singer \cite[Conjecture~10]{BSS} formulate three assertions of Christol and
Andr\'e. The first predicts a rational diagonal representation. The second
predicts algebraicity when zero is ordinary for the minimal operator. The
third predicts algebraicity when that operator has a logarithm-free local
basis at zero. With diagonals taken at a regular origin, Theorem~\ref{thm:local}
gives the implications
\[
                    \textup{(1)}\ \Longrightarrow\
                    \textup{(3)}\ \Longrightarrow\ \textup{(2)} .
\]
Here D-finiteness means the existence of a nonzero linear differential
equation over $\Q(t)$, and global boundedness means positive radius of
convergence and $af(bt)\in\Z[[t]]$ for some positive integers $a,b$.
In particular the algebraicity test in \cite[Theorem~12]{BSS} is unconditional
for a supplied rational diagonal. A rational series has the same minimal
operator after extending constants from $\Q$ to $\C$. Indeed, with order
and polynomial degrees bounded, an annihilator is a solution of linear
equations over $\Q$ in finitely many unknowns. The same rank argument
gives descent of algebraicity. We leave the diagonal representation
conjecture open.

Hassani, Maillard and Zenine \cite[\S1]{HMZ} relate the logarithm power at
zero to the least number of variables in a diagonal representation.
Harder and Kramer-Miller \cite[Theorem~2.6 and Corollary~2.7]{HKM} bound
the block size at zero in terms of the number of variables, over a number
field. Here the bound on all other block sizes uses only the actual blocks
at zero. The proof gives a realization of $A$ as a quotient of a local
system underlying an effective variation of mixed Hodge structure of
weights at most $b_0(1)-1$. This bound on the weights is optimal.

\subsection{Ordinary differential systems}
A holomorphic germ is called \emph{ordinary} here if it is a coordinate of
a solution of
\begin{equation}\label{ODE}
                 y'=F(t,y),\qquad y(0)=y_* ,
\end{equation}
with $F$ rational over $\C$ and regular at $(0,y_*)$. The dimension of
the system is unrestricted. A rational observation regular at the initial
state may be adjoined by the chain rule. This condition concerns a
realization of one function. It does not require that zero be ordinary
for its minimal linear operator, if one exists.

For variables $\uvar$ centered at zero, let $\cR(\uvar)$ consist of the germs
\begin{equation}\label{ct}
 B(\uvar)=\CT_{\z}\frac{P(\uvar,\z)}{Q(\uvar,\z)},\qquad
 Q(0,\z)\in\C[\z],\qquad Q(0,0)\ne0 ,
\end{equation}
where $P,Q$ are polynomials in $\uvar$ and Laurent polynomials in the
auxiliary variables $\z=(z_1,\ldots,z_d)$. We allow $d=0$. The constant
term is taken by integration on fixed small circles and will be described
in Section~\ref{sec:torus}.

\begin{theorem}\label{thm:implicit}
Let $f_1,\ldots,f_m$ be ordinary germs vanishing at zero, algebraically
independent over $\C(t)$. Then
\[
     \cR(t,Y_1,\ldots,Y_m)\ \longrightarrow\ \C\{t\},\qquad
     B\longmapsto B(t,f_1(t),\ldots,f_m(t))
\]
is injective.
\end{theorem}

\begin{cor}\label{cor:ordinary}
An ordinary germ $f$ satisfying any nonzero equation
$B(t,f(t)-f(0))=0$ with $B\in\cR(t,Y)$ is algebraic. In particular,
a rational diagonal which is ordinary in the sense of \eqref{ODE}
is algebraic.
\end{cor}

For the last assertion use $B(t,Y)=Y-\Diag R(t)+\Diag R(0)$.

In the setting of Litt's Problem~1 \cite{Litt}, this gives a consequence
for a fixed rational initial jet. A transcendental D-finite solution with
only finitely many primes in its denominators would refute Christol's
diagonal conjecture. Indeed, the solution is convergent by ordinary
existence. At each of the finitely many primes the denominators grow
at most exponentially, as shown in Section~\ref{sec:consequences}.
A single rescaling therefore gives global boundedness. The argument does
not assert that an integral ordinary solution is D-finite or a diagonal.
See also Lam and Litt \cite[Conjectures~1.1.1 and~1.3.6]{LL}.

\subsection{Two uses of the same cycle}
The contour representing a diagonal gives a rational vector $v$ of
type $(0,0)$ in a limiting mixed Hodge structure. Two different
properties of its orbit will be useful.

First, its monodromy span is itself a variation. On that span the
relative monodromy filtration places $v$, modulo weights below $k$,
in the image of the $k$-th power of the local logarithm. This assertion
survives a quotient by the kernel of period evaluation, even when the
kernel carries no Hodge structure.

Second, the normal subgroup generated by one unipotent local loop has
the same orbit on $v$ as connected algebraic monodromy. A relation
observed on just one trajectory is preserved initially in a single
direction. Loops in nearby trajectories within a punctured flow box promote
this invariance to invariance under all conjugates of the loop. The
orbit assertion then allows descent to the Zariski closure.

\section{A cyclic local system at a degeneration}\label{sec:hodge}

Let $S$ be a smooth connected complex quasi-projective variety.
All variations in what follows are admissible graded-polarizable variations
of rational mixed Hodge structure with an integral lattice. Let $\V$
be such a variation, with fibre $V$, weight filtration $W$, and monodromy
image $\Gamma$. Write $G$ for the identity component of its Zariski
closure and $\g$ for $\Lie G$. Both are defined over $\Q$.
A marked degeneration consists of a map from a punctured smooth algebraic
curve near a missing point to $S$ and a path identifying a nearby fibre with
$V$. Write $T$ for the local loop and, after a finite base change, put
\[
                     N=\log(T^e),\qquad T^e\text{ unipotent}.
\]
Increasing $e$ only rescales $N$. We always work after sufficient
ramification for any finite covers in use.

\subsection{Hodge-theoretic conventions}
On the limit $V_{\limt}$ the weight filtration is the relative monodromy
filtration $M=M(N,W)$. We use the standard results on admissible limits
of Steenbrink--Zucker \cite[\S\S3--4]{SZ}, Kashiwara \cite{Kash} and
Saito \cite{Saito}. We spell out the properties needed here. The limit is
functorial, exact, and compatible with tensor operations. Each $W_jV$
is a subobject of the limit. On $D_j=\Gr^W_j V$ the induced filtration
satisfies
\begin{equation}\label{relmon}
 N M_i\subset M_{i-2},\qquad
 N^a:\Gr^M_{j+a}D_j\xrightarrow{\ \sim\ }\Gr^M_{j-a}D_j
 \quad (a\geq0).
\end{equation}
The Tate twist for $N$, of type $(-1,-1)$, is suppressed in the linear
maps. We take $\Q(-1)$ to have type $(1,1)$. We use the functorial
Deligne splitting $I^{p,q}$ and strictness of morphisms of mixed Hodge
structures \cite[\S2]{DelH}.

We call a variation \emph{effective} if $F^0 V_\C=V_\C$. This condition
persists in every limit, since the entire fibre is unchanged under the
normalization used to form the limiting filtration. Hodge symmetry on
the pure graded pieces shows that both Hodge indices are nonnegative.
In particular $M_{-1}V=0$ for an effective limit. Applying \eqref{relmon}
to each $D_j$ gives
\begin{equation}\label{eff}
       M_{2j}W_j V=W_j V,\qquad N^{j+1}W_j V=0\quad(j\geq0).
\end{equation}
Indeed $M_{2i}D_i=D_i$ for each $i$, and one proceeds up the weight
filtration. This reasoning allows extensions between the pure pieces.

\subsection{Extending a subspace from the limit}
We use the theorem of the fixed part for admissible variations
\cite[\S4]{SZ}, \cite[\S5, proof of Theorem~1]{Andre}.
The monodromy invariants form a constant subvariation, including after a
finite \'etale cover and in tensor constructions. In particular the Hodge
structure on this subspace can be read in a limit. All subvariations
and quotients are taken in the admissible category. For rational
subsystems the intersection with an integral lattice again supplies
a lattice.

\begin{lem}\label{det}
Suppose a rational subspace $B\subset V$ is monodromy stable and is a
sub-mixed Hodge structure either at one fibre or in one limit.
Then it underlies a subvariation of $\V$.
\end{lem}
\begin{proof}
The case $B=0$ is immediate. Put $q=\dim B>0$. The action on $\bigwedge^q B$ has image in
$\{\pm1\}$ by intersection with the integral lattice. Pass to the finite
cover killing this sign. The determinant line lies in the fixed part
of $\bigwedge^q V$. It is a Hodge substructure there at the specified
fibre or limit, by strictness. Since the fixed part is constant, the line
is a constant subvariation. The kernel of the wedge map
\[
       \V\longrightarrow
       \Hom\bigl(\textstyle\bigwedge^q B,\bigwedge^{q+1}\V\bigr)
\]
has fibre $B$. It descends, since the original subspace is monodromy
stable and its filtrations are induced.
\end{proof}

\begin{lem}\label{lie}
The Lie algebra $\g\subset\End V$ underlies a subvariation.
It satisfies $W_0\g=\g$, and $\rr=\Gr^W_0\g$ is semisimple.
\end{lem}
\begin{proof}
We give the fixed-part argument to make explicit the use of mixed
coefficients. Pass to the finite cover on which the monodromy closure
is $G$. By the following form of Chevalley's stabilizer argument,
there is a rational line in a finite sum $E$ of tensor
constructions on $V,V^\vee$ whose stabilizer is $G$. Indeed, take the
subspace of functions vanishing on $G$ in a large finite-dimensional
translation-stable piece of the coordinate ring of $\mathrm{GL}(V)$
containing generators of the defining ideal. Its stabilizer under right
translations is $G$, and its top exterior power gives the line. Such
pieces can be taken to be polynomials of bounded degree divided by a
fixed power of the determinant. They and their exterior powers embed
in tensor constructions in characteristic zero.

The lattice argument of Lemma~\ref{det} and connectedness show that
$G$ fixes this line pointwise. Thus $G$ is the pointwise stabilizer of
the full fixed space $E^G$. The fixed part is a constant subvariation. Consequently
$\g$ is the kernel of the morphism of variations
\[
 \End V\longrightarrow\Hom(E^G,E),\qquad
 A\longmapsto (u\longmapsto A\cdot u),
\]
with the infinitesimal tensor action. The kernel descends because
$\Gamma$ normalizes $G$.

Monodromy preserves $W$. The kernel of the action of $\g$ on
$\bigoplus_j D_j$ is exactly $W_{-1}\g$. Its image is the Lie algebra
of connected monodromy on that direct sum. Apply Andr\'e's normality
theorem \cite[\S5, Theorem~1]{Andre}, \cite[Theorem~2.6]{BT} to the
direct sum of polarizable pure variations. Its
Mumford--Tate group is reductive, so the image is a semisimple ideal
in the Lie algebra of the derived group.
\end{proof}

\begin{prop}\label{cyclic}
Suppose $v\in V_\Q$ defines a morphism $\Q(0)\to V_{\limt}$.
Then the rational local system generated by $v$ under $\Gamma$ is a
subvariation $\U\subset\V$. Its limit contains $v$ as a class of type
$(0,0)$.
\end{prop}
\begin{proof}
First pass to the connected finite Galois cover corresponding to the
inverse image of $G$ in the fundamental group. On it consider
\[
 U^\circ=\sum_{n\geq0}\Span_\Q
               \{A_1\cdots A_n v:A_i\in\g_\Q\}.
\]
This sum stabilizes in finite dimension. It is the rational span of the
connected orbit, since a Lie-stable subspace is stable under the connected
group in characteristic zero. By Lemma~\ref{lie}, each summand is the
image of a morphism of limiting mixed Hodge structures
$\g_{\limt}^{\otimes n}\otimes\Q(0)\to V_{\limt}$ obtained by evaluation.
Consequently $U^\circ$ is a subobject in the limit. Lemma~\ref{det}
turns it into a subvariation on the cover.

Sum the translates of this subvariation by the deck group in the pullback
of $\V$. Their sum descends and has fibre $U=\Span_\Q(\Gamma v)$.
Exactness of the limit and strictness give the final assertion.
\end{proof}

\subsection{Bounding the weights of a quotient}
The following elementary consequence of the relative filtration is central.
For effective $\U$ and $v\in M_0 U$ one has
\begin{equation}\label{decomp}
                       v\in W_{k-1}U+N^k U\quad(k\geq1).
\end{equation}
Indeed, start with $v\in W_jU\cap M_0U$ for $j$ sufficiently large.
For $j\geq k$, the image of $v$ in $\Gr^W_jU$ lies in $M_0$.
By \eqref{relmon}, this image equals $N^j$ of a vector in $M_{2j}$
of that graded piece, since $M_{-1}=0$. Lift the latter vector to
$u_j\in M_{2j}U\cap W_jU$. Then $v-N^ju_j$ lies in $W_{j-1}U\cap M_0U$.
Iteration proves \eqref{decomp}.

\begin{theorem}\label{bound}
Let $\V$ be effective and $v$ as in Proposition~\ref{cyclic}, with
$Tv=v$. Let $q:U_\C\twoheadrightarrow A$ be any nonzero quotient of
complex local systems. Put $a=q(v)$ and let $r+1$ be the largest
Jordan block of $T$ on the generalized $1$-eigenspace $A_1$.
Then
\begin{align}
 q(W_r U_\C)&=A,\label{wt}\\
 a&\in q(W_{r-1}U_\C)+(T-1)^r A_1 .\label{mark}
\end{align}
At every curve degeneration of $S$ all local Jordan blocks on $A$
have size at most $r+1$.
\end{theorem}
\begin{proof}
The vector $a$ generates $A$ under monodromy and is fixed by $T$.
Apply $q$ to \eqref{decomp} with $k=r+1$ and project to $A_1$.
The projection is a polynomial in $T$, hence preserves the image of
each $W_i$. On $A_1$, $N$ is $T-1$ times an invertible polynomial
in $T-1$. The term $N^{r+1}$ disappears there. Thus $a\in q(W_r U_\C)$,
which implies \eqref{wt} by cyclicity. The same argument with $k=r$
gives \eqref{mark} when $r>0$. When $r=0$ this inclusion is immediate.

At a second degeneration apply \eqref{eff} to the variation $W_r\U$.
The logarithm of a unipotent power on that variation has $(r+1)$-st
power zero. Passing to the quotient \eqref{wt} gives the block bound,
since a positive power does not change the size of any individual
Jordan block with nonzero eigenvalue.
\end{proof}

When $r=0$, the polarizable integral variation $W_0\U$ has type
$(0,0)$. Its monodromy preserves a positive definite form and a lattice,
so is finite. When $A$ is irreducible and $r>0$, $q(W_{r-1}U_\C)$
is zero. Otherwise it would equal $A$, contradicting \eqref{eff}
at the first degeneration. These deductions use no Hodge structure on
$A$ or on the kernel of $q$.

\section{The small torus in the limit}\label{sec:torus}

Let $X$ be smooth and irreducible near $o$. In \eqref{ct} we now allow
coefficients regular on an algebraic neighborhood of $o$ in $X$.
The condition on $Q$ means that after specializing at $o$ there are no
negative exponents and the resulting polynomial is a unit at $\z=0$.
Write $\T^d=(\C^\times)^d$ and, for $x$ near $o$, put
\[
 U_x=\{\z\in\T^d:Q(x,\z)\ne0\},\qquad
 \omega_x=\frac{P(x,\z)}{Q(x,\z)}
                \frac{\dd z_1}{z_1}\wedge\cdots\wedge\frac{\dd z_d}{z_d}.
\]
Choose small positive radii $\epsilon_i$ and orient each circle positively.
The germ is
\begin{equation}\label{period}
 B(x)=(2\pi i)^{-d}\int_{\{|z_i|=\epsilon_i\}}\omega_x .
\end{equation}
The denominator stays nonzero on this compact torus for $x$ sufficiently
near $o$. The resulting germ is independent of the small radii. To see
this, interpolate between two choices inside a polydisc on which
$Q(o,\z)$ has no zeros and use compactness of the interpolating chain.
The same argument applies to the homology class. Sums and products
use separate auxiliary variables. Differentiation in a parameter preserves
the displayed form. For a diagonal, apply this construction to
\begin{equation}\label{subst}
                 R\bigl(t/(z_1\cdots z_d),z_1,\ldots,z_d\bigr).
\end{equation}
Termwise integration for small $t$ gives the required coefficient extraction.

Assume $d>0$. After restricting the parameter to a nonempty smooth
Zariski open $S\subset X$, the cohomology of $U_x$ gives an admissible
variation and its regular singular algebraic Gauss--Manin connection.
One can compactify over $X$, resolve the boundary and shrink the base so
that the compactification and all boundary strata are smooth over $S$.
The logarithmic de Rham construction and the geometric direct image
then give the variation, with lattice modulo torsion, and the algebraic
section $[\omega_x]$ \cite{DelR,DelH,Saito}. We use
\[
                     \V_x=H^d(U_x,\Q)^\vee(-d).
\]
This variation is effective. Indeed the logarithmic complex has no
differential forms of degree above $d$. The Hodge indices of $H^d$
are therefore at most $d$. The torus of \eqref{period} defines a flat
rational vector $v$ on the part of $S$ sufficiently near $o$.
Under the Tate normalization its pairing with the de Rham class of
$\omega_x$ is \eqref{period}.

\begin{lem}\label{tor}
Along every smooth algebraic curve germ through $o$ mapping the puncture
into $S$, the marked class gives a morphism
$\Q(0)\to V_{\limt}$ after unipotent base change.
\end{lem}
\begin{proof}
Let $\tau$ be a local parameter on the curve. Replace $\tau$ by $s^m$
with $m$ sufficiently divisible for unipotence and greater than the
absolute value of every negative exponent in $Q$. This can be done on
an algebraic curve by normalization of a finite cover. Near the point
over the origin use the product model
\begin{equation}\label{model}
                         z_0z_1\cdots z_d=s .
\end{equation}
For $s\ne0$ its fibre is the full torus, parametrized by $z_1,\ldots,z_d$.

On the curve, the coefficient of a Laurent monomial with any negative
exponent vanishes at $\tau=0$. Its pullback is divisible by $s^m$.
Replacing this factor by $(z_0\cdots z_d)^m$ makes the monomial regular
and zero at the all-zero point $b$ of \eqref{model}. Thus $Q$ extends
there with value $Q(o,0)\ne0$. The two punctured families, for $U$
and for the full torus, coincide in a neighborhood of $b$.

Here is the comparison of mixed Hodge structures that this local
calculation supplies. Write $F_b$ for the nearby fibre in a small polydisc
at $b$, with the mixed Hodge structure from the nearby-cycle stalk.
There are restriction maps
\begin{equation}\label{stalk}
 H^d(U_s,\Q)_{\limt}\ \longrightarrow\ H^d(F_b,\Q)\
        \longleftarrow\ H^d(\T^d,\Q)_{\limt}.
\end{equation}
In detail, take the closure of the product model in a product of projective
lines over the curve and let $\pi$ be the projective map to the curve.
For either punctured family let $j$ be its open inclusion into this
closure. We can work over an affine curve, with $s$ vanishing only
at the marked point. Both punctured families are affine, so $j$ is
affine. Thus $\mathcal M=Rj_*\Q[d+1]$ is perverse and carries its
mixed Hodge module structure. With the perverse normalization
$\psi^p=\psi[-1]$, Saito's projective direct image theorem
\cite[Theorems~0.1 and~2.14]{Saito} gives
\[
 \psi_s^p\,{}^p\!{\mathcal H}^0 R\pi_*\mathcal M
     \simeq H^0\bigl(\pi^{-1}(0),\psi_{s\circ\pi}^p\mathcal M\bigr).
\]
The left side is the limit of fibre cohomology in degree $d$, since
on the punctured curve the usual direct image is shifted by $d+1$.
Its degree $-1$ cohomology is the degree $d$ local system, so its
zeroth perverse cohomology there is that local system shifted by one. Restrict the right side by
adjunction to $H^0(i_b^*\psi_{s\circ\pi}^p\mathcal M)$, where $i_b$
includes the point $b$. This is $H^d(F_b,\Q)$ in ordinary indexing.
Indeed the shift $[d+1]$ in $\mathcal M$ and the shift $[-1]$ in
$\psi^p$ leave $[d]$ at the point. The two stalks on the right agree because nearby cycles use only the
punctured germ. This gives \eqref{stalk} without applying proper base
change to the open family.

In logarithmic radial coordinates the portion of the fibre in the
polydisc is the product of $(S^1)^d$ and a nonempty convex region.
The inequalities are upper bounds on $\log|z_i|$ and a lower bound on
their sum from the bound on $|z_0|$. Fixed small radii lie in this
region for $s$ small enough. Hence the right arrow of \eqref{stalk}
is an isomorphism, and its source is the constant $\Q(-d)$.
Composing the left arrow with its inverse evaluates on the generating
torus. Dualizing and twisting by $(-d)$ gives exactly the asserted
morphism.
\end{proof}

\begin{rem}\label{number}
The weights of $\V$ are at most $d-1$. In fact $W_d H^d(U_x,\Q)$
is the image from the smooth compactification $(\PP^1)^d$
\cite[Corollary~3.2.17]{DelH}. The restriction factors through $\T^d$,
on which all positive-degree classes from this compactification vanish.
The weights of $H^d(U_x)$ are thus at least $d+1$. Dualizing and twisting
gives the bound. Together with \eqref{eff} it recovers the rational
case of the variable bound $b_0\leq d$ for $d+1$ variables, here over
$\C$. The case $d=0$ simply gives a rational function.
\end{rem}

\section{The minimal differential equation}\label{sec:linear}

Take $X$ to be an open of the time line and the period \eqref{period}
given by \eqref{subst}. Use the small punctured disc at zero for the
marked degeneration. The case of a rational function itself is immediate,
so we can assume $d>0$. In a flat trivialization about the base point
define the linear map to analytic germs
\[
       q:U_\C\longrightarrow\cO_{t_*},\qquad
       w\longmapsto\langle[\omega_t],w(t)\rangle ,
       \qquad U=\Span_\Q(\Gamma v).
\]
Here $w(t)$ denotes flat transport, with the normalization of
\eqref{period}. Its image $A'$ is exactly the complex span of the
continuations of $f$. Its kernel is monodromy stable, by continuation
of the zero germ. Thus $A'$ defines a quotient local system.

\begin{lem}\label{min}
The space $A'$ is the full solution space of $L_f$. In particular the
operator is regular singular and has quasi-unipotent local monodromy.
\end{lem}
\begin{proof}
By Proposition~\ref{cyclic} and the regular singular Riemann--Hilbert
equivalence \cite[II, Theorem~5.9]{DelR}, $U_\C$ corresponds to an
algebraic flat subbundle and the kernel corresponds to an algebraic flat
subbundle of it. The period functional vanishes on this kernel as a
bundle map, since it vanishes on a flat basis throughout a neighborhood.
It therefore induces a rational functional $\lambda$ on the regular
singular quotient bundle of rank $m=\dim A'$.

The first $m+1$ successive covariant derivatives of $\lambda$, starting
with $\lambda$, are dependent over $\C(t)$. A resulting scalar equation
of order at most $m$ annihilates $A'$. Conversely every equation
annihilating $f$ annihilates its continuations. Deleting extra poles of
an equation does not shrink the monodromy image, since loops can avoid
finitely many extra points. Thus its order is at least $m$. The first
$m$ functionals consequently form a rational cyclic basis, identifying
the scalar equation with the regular singular quotient at the generic
point. This proves the assertion, including at apparent singularities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Lemma~\ref{tor} supplies the limiting class and the fixed contour gives
$T_0v=v$. By Lemma~\ref{min} we may use the quotient $q$ in
Theorem~\ref{bound}. This yields \eqref{main} and, in the irreducible
case, \eqref{chain}. It also gives a realization with weights at most
$r$. No smaller upper bound is possible for an effective realization,
even as a subquotient, by \eqref{eff} at zero.

If $r=0$ then $A$ has finite monodromy by the observation following
Theorem~\ref{bound}. On a finite cover killing monodromy, the branches
are single-valued with at most polynomial growth at the missing points,
by regular singularity. They extend meromorphically to the compactified
curve. Hence $f$ is algebraic. Conversely, the continuations of an
algebraic $f$ form a finite set, so monodromy on their span is finite.
\end{proof}

\begin{ex}\label{ex:strict}
The comparison between distinct singularities gives a test even when
the local solutions at zero already contain logarithms. Put
\[
 H_a(t)=\sum_{n\geq0}\frac{(a)_n^2}{(2a)_n n!}\,t^n,\qquad
 F_m(t)=H_{1/2}(t)H_{1/3}(t)^m,\quad m\geq1 ,
\]
where $(a)_n=a(a+1)\cdots(a+n-1)$ and $(a)_0=1$.
These rational-coefficient D-finite series $F_m$ are not rational diagonals.

Indeed $H_a$ satisfies
\[
 t(1-t)H_a''+\bigl(2a-(2a+1)t\bigr)H_a'-a^2H_a=0 .
\]
At zero the exponents are $0$ and $1-2a$. Thus products of the
indicated solutions have at most one power of a logarithm there.
At one both exponents are zero. Stirling's formula gives the coefficient
asymptotic $\Gamma(2a)/(\Gamma(a)^2n)$ for either value of $a$.
The marked solution therefore diverges on approach to one along the real
interval, and the regular singular expansion has a nonzero logarithmic
term. The product has a term of degree $m+1$ in $\log(1-t)$.
To see that a logarithm also occurs at zero, continue once around one.
For $H_{1/2}$ the circuit adds a nonzero multiple of $H_{1/2}(1-t)$,
by symmetry of its equation. This has a logarithm at zero. The returned
$H_{1/3}^m$ is nonzero and contains no logarithm at zero, so this
term survives multiplication.

The continuations of $F_m$ lie in the space of products, whose equation is regular
singular by tensor operations. As in Lemma~\ref{min}, their span is the
solution space of the minimal equation. Consequently $b_0=2$ and
$b_1=m+2$, contradicting \eqref{main} for a diagonal.
\end{ex}

\section{The orbit of a limiting class}\label{sec:orbit}

To treat a moving relation we need the orbit of $v$, rather than just
the local system it generates. Return to the notation of
Section~\ref{sec:hodge}. Write $H$ for the closed normal subgroup
of $G$ generated by $T^e=\exp N$, enlarging $e$ so that $T^e\in G$.
This subgroup is unchanged by any further positive power, since the
powers are Zariski dense in the one-parameter unipotent subgroup when
$N\ne0$. The normal closure is defined over $\Q$.

\begin{theorem}\label{orbit}
If $\V$ is effective and $v\in V_\Q$ defines a morphism
$\Q(0)\to V_{\limt}$, then
\begin{equation}\label{orbitidentity}
                       H(\C)v=G(\C)v .
\end{equation}
\end{theorem}

The normal closure may be a proper subgroup. The conclusion specifies
its orbit on the marked class. In particular, for a tuple of marked
classes it is the joint monodromy group that occurs in \eqref{orbitidentity},
by applying the theorem to the direct sum.

\begin{proof}
Let $\h=\Lie H$ and $\s=\{A\in\g:Av=0\}$. These are rational Lie
subalgebras, and $\h$ is an ideal. We prove $\g=\h+\s$.
Evaluation on $v$ is a morphism $\g_{\limt}\to V_{\limt}$.
By effectivity and functoriality of the Deligne splitting,
\begin{equation}\label{kill}
 M_{-1}\g\subset\s,\qquad
 I^{a,b}\g_{\limt}\subset\s_\C\quad\text{if }a<0\text{ or }b<0 .
\end{equation}

Write $\bar N$ for the image of $N$ in $\rr=\Gr^W_0\g$.
The Lie algebra $\rr$ is semisimple by Lemma~\ref{lie}. Decompose it as
$\rr_1\oplus\rr_0$, where $\rr_1$ is the sum of the rational simple
ideals on which $\bar N$ has nonzero projection. The image of $\h$
contains $\rr_1$, since it is a rational ideal containing $\bar N$.

\smallskip
\noindent\emph{Negative weights.}
For $j<0$ put $E=\Gr^W_j\g$. The bracket gives an $\rr$-action on
$E$, since bracketing with $W_{-1}\g$ lowers $W$. Lifting the first
entry to $\h$ and the second to $W_j\g$ gives
\[
          [\rr_1,E]\subseteq
          \im\bigl(\h\cap W_j\g\longrightarrow E\bigr).
\]
Complete reducibility gives $E=[\rr_1,E]+E^{\rr_1}$.
On the invariant summand the induced logarithm $\ad\bar N$ is zero.
For a monodromy filtration centered at $j$, the kernel of the
nilpotent lies in $M_j$. Indeed in a Jordan string of length $b+1$
the last vector has filtration index $j-b$. Thus $E^{\rr_1}$ lifts into
$W_j\g\cap M_j\g$. This space is in $\s$ by \eqref{kill}. Descending
from $j=-1$ to the lowest weight proves
\begin{equation}\label{negative}
                       W_{-1}\g\subset\h+\s .
\end{equation}
Here it is important to use the monodromy filtration on each
$\Gr^W_j\g$ before lifting.

\smallskip
\noindent\emph{The remaining simple factors.}
Pass to a finite cover with connected monodromy closure. Its adjoint
action preserves every rational simple ideal of $\rr$, since there are
finitely many. The bracket is a morphism of pure Hodge structures of
weight zero. The connected Mumford--Tate group of a fibre therefore
acts by Lie automorphisms preserving each simple ideal. These flat
ideals are subvariations, also by Lemma~\ref{det}.

The logarithm of local monodromy on $\rr_0$ is $\ad\bar N=0$ there.
The limit is pure of weight zero with unchanged Hodge numbers.
Each nonzero rational simple ideal in $\rr_0$ has a nonzero component
of type $(a,-a)$ for some $a\ne0$. Otherwise it would be of type
$(0,0)$ everywhere. Its polarization and the lattice induced from
the graded endomorphisms would give finite monodromy. This contradicts
the nonzero adjoint action of that simple ideal on itself.

The projection $\g_{\limt}\to(\rr_0)_{\limt}$ is a surjective Hodge
morphism. By \eqref{kill} its components of nonzero Hodge degree in the
target lie in the complexified image of $\s$. The complex Lie subalgebra
generated by these components is an ideal. In fact, bracketing with
degree zero preserves the generating subspace, and bracketing with a
nonzero degree already acts from inside the subalgebra.

The smallest rational subspace containing this ideal after complexification
is a rational ideal. To see this, take its inverse image under each
rational adjoint operator and use minimality. It projects nontrivially to
each rational simple factor, so it is all of $\rr_0$. Since the image of
$\s$ is a rational Lie subalgebra it surjects onto $\rr_0$.
Together with \eqref{negative} and the inclusion of $\rr_1$ in the
image of $\h$, this proves $\g=\h+\s$.

Thus the $H$-orbit has full tangent dimension in $Gv$ and is open
there. By normality all $H$-orbits in $Gv$ are translates of this open
orbit. The variety $Gv$ is irreducible, so two such orbits cannot be
disjoint. This proves \eqref{orbitidentity}.
\end{proof}

\section{Restriction to a single trajectory}\label{sec:restrict}

Let $X$ be a smooth irreducible complex algebraic variety with a regular
vector field $D$ and a regular function $t$ satisfying $Dt=1$. These
data need only be regular near a point $o$ with $t(o)=0$, since we can
shrink $X$. Let $\gamma$ denote the trajectory through $o$, parametrized
by $t$, and suppose its germ is Zariski dense in $X$.

\begin{theorem}\label{restrict}
For every constant term $B$ as in Section~\ref{sec:torus} with
coefficients regular near $o$,
\[
             B(\gamma(t))=0\quad\Longrightarrow\quad
             B=0\ \text{as a germ at }o\text{ on }X .
\]
\end{theorem}

Two issues arise in applying Theorem~\ref{orbit}. The given trajectory
need not be algebraic. Also, a space of relations on it need only be
preserved in the direction $D$.

\begin{lem}\label{approx}
Let $S\subset X$ be a nonempty Zariski open. A sufficiently small
punctured portion of $\gamma$ lies in $S$. Its loop is homotopic there,
up to transport of the base point, to a loop of an algebraic curve
approaching $o$. For the variation of Section~\ref{sec:torus} the
homotopy identifies the marked vectors.
\end{lem}
\begin{proof}
Choose an affine neighborhood of $o$ with \'etale coordinates
$(t,z_1,\dots,z_l)$ centered at $o$, and a nonzero regular function $b$
vanishing on the part of $X\setminus S$ in that neighborhood. Use $b=1$ if that complement
is empty. Density gives a finite order $m$ for $b\circ\gamma$.
In the local inverse chart replace the transverse coordinates of
$\gamma$ by their Taylor polynomials of degree greater than $m$.
The local inverse image of this polynomial graph is a smooth algebraic
curve germ. Linear interpolation of the transverse coordinates preserves
the leading term of $b$ on every arc, with uniform error $O(t^{m+1})$
by compactness. Thus the punctured arcs stay in $S$ on a common disc.
The fixed contour of \eqref{period} is valid throughout the homotopy
after reducing the radius.
\end{proof}

\begin{prop}\label{propagate}
Let $(E,\nabla)$ be a regular singular algebraic flat bundle on $S$.
At a nearby point of $\gamma$ choose a flat vector $v$, continued along
a sector of the punctured arc. Suppose a positive power $T^e$ of the
arc loop is unipotent in the connected algebraic monodromy group $G$.
Let $H$ be its closed normal closure in $G$, and assume $Hv=Gv$ over
$\C$. If a rational section $\lambda$ of $E^\vee$ satisfies
\begin{equation}\label{relation}
            \langle\lambda(\gamma(t)),v(t)\rangle=0
\end{equation}
identically, then $\lambda$ annihilates the continued flat vector on a
full analytic neighborhood of a general nearby point of the arc.
\end{prop}

\begin{proof}
Let $K=\C(X)$. The rational relations form a $K$-subspace
\[
 B_K=\{\ell\in E_K^\vee:
                  \langle\ell(\gamma(t)),v(t)\rangle=0\}.
\]
Indeed density allows evaluation of every nonzero rational denominator
as a nonzero meromorphic germ. Differentiating gives
$\nabla^\vee_D B_K\subset B_K$. Choose a rational basis, clear
denominators in its differentiated equations and shrink $S$ so that the
basis spans a subbundle $B\subset E^\vee$, preserved in direction $D$,
with $\lambda$ a regular section of $B$. Deleting a proper algebraic
subset from the smooth base induces a surjection on fundamental groups
by perturbation of loops. We retain the same monodromy image and may
use a smaller punctured arc by Lemma~\ref{approx}.

\smallskip
\noindent\emph{Closed loops.}
Choose a holomorphic flow box $(s,c)\mapsto x(s,c)$ about $o$ with
$x(s,0)=\gamma(s)$, $t(x(s,c))=s$ and $\partial_s x=D(x)$.
A compact annulus of positive width around a small circle in $s$ at
$c=0$ lies in $S$. For all small $c$ it remains there. Each circle at
fixed $c$ is a closed path, since the flow box is defined across $s=0$.
Transport along the path preserves $B$ by the differential equation
in direction $D$. Starting at any point of the open annulus and varying
$c$ gives a full-dimensional open on which the loop acts in flat
coordinates by the same matrix, by homotopy through the annuli.

\smallskip
\noindent\emph{All conjugates.}
Trivialize the pullback of $E$ to the universal cover of $S$ by parallel
transport. The pulled-back $B$ defines a holomorphic map to a
Grassmannian. Invariance under the fixed dual action of $T^e$ is a
closed analytic condition on this map. It holds on an open set of
lifts by the preceding paragraph, hence everywhere. Evaluating at all
lifts of one point shows that all monodromy conjugates of $T^e$
preserve the relation subspace there in the dual action. Its stabilizer
is algebraic, so all $G$-conjugates, and therefore $H$, preserve it.
This holds along the original arc with our flat identification.

\smallskip
\noindent\emph{Algebraic descent.}
The fibres of $B$ along the marked arc annihilate $v$. By the invariance
just proved they annihilate $Hv=Gv$. On the connected finite \'etale
cover for the identity component of monodromy, the span of $Gv$
is a flat subsystem. It is an algebraic subbundle $E_0$ by
\cite[II, Theorem~5.9]{DelR}. A branch of the lifted sector is Zariski
dense on this cover. Indeed a proper closed subset has lower dimension,
and its image under a finite map cannot contain the original dense
sector. Hence the rational section $\lambda|_{E_0}$, zero along the
lift, is identically zero. Descending over a small simply connected open
proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{restrict}]
The rational case $d=0$ follows from density. Otherwise take the
variation and marked class of Section~\ref{sec:torus}. Lemmas~\ref{approx}
and~\ref{tor} allow us to apply Theorem~\ref{orbit} to the loop of the
actual trajectory. Use the de Rham class of $\omega$ for $\lambda$
in Proposition~\ref{propagate}. It gives vanishing of $B$ on an open
subset in the neighborhood where \eqref{period} defines one holomorphic
function. The identity theorem gives the required germ at $o$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:implicit}]
Combine the systems for the $f_i$ and include the time coordinate.
Let $X$ be the Zariski closure of the full trajectory in the domain of
regularity. Its ideal is prime by evaluation in holomorphic germs, and
stable under the time vector field $D$ by differentiation.

The marked point is smooth on $X$. Indeed, for a local column of
ideal generators $g$ we have $Dg=Cg$ for a regular matrix $C$.
Uniqueness for the resulting linear system shows that the local flow
preserves $X$ in both directions. It therefore preserves the singular
locus. If the initial point were singular, the dense trajectory would
lie in that proper closed subset.

The projection of $X$ to $(t,f_1,\ldots,f_m)$ is dominant by algebraic
independence. A relation as in the theorem pulls back to a constant
term on $X$ vanishing along the trajectory. Theorem~\ref{restrict}
makes it zero near the marked point. The submersion locus of the
projection meets every such neighborhood. Its image contains a nonempty
open, so the original holomorphic germ vanishes.
\end{proof}

\section{Consequences and examples}\label{sec:consequences}

\subsection{Changing the coefficient field}
Let $K$ be the field of meromorphic germs generated by $\C(t)$ and
the univariate constant terms \eqref{ct}. In particular $K$ contains
rational diagonals and all their derivatives.

\begin{cor}\label{base}
For any finite tuple $y$ of ordinary germs,
\[
        \operatorname{trdeg}_{K} K(y)
              =\operatorname{trdeg}_{\C(t)}\C(t,y).
\]
\end{cor}
\begin{proof}
Choose a maximal algebraically independent subtuple over $\C(t)$,
and subtract its initial constants. A polynomial relation over $K$
would, after clearing denominators, have coefficients in $\cR(t)$
with at least one nonzero coefficient. It would give a nonzero germ
in the source of Theorem~\ref{thm:implicit}, contradicting injectivity.
The remaining coordinates stay algebraic over the selected subtuple.
\end{proof}

\subsection{An integral implicit function}
Let $A(y)=\sum_{n\geq0}\binom{2n}{n}^2y^n=H_{1/2}(16y)$. We have
\[
 A(y)=\CT_{z,w}\frac{1}{1-y(2+z+z^{-1})(2+w+w^{-1})}.
\]
To see the logarithm on returning to zero, write $H=H_{1/2}$.
Its equation in Example~\ref{ex:strict} is invariant under $t\mapsto1-t$.
The solution $H$ has a nonzero logarithmic term at one, whose coefficient
is a nonzero multiple of the unique holomorphic solution $H(1-t)$ there.
A circuit adds a nonzero multiple of $H(1-t)$, which has a logarithm at
zero. In particular $A$ is transcendental.

The equation
\[
                f=t A(f),\qquad f=t+4t^2+52t^3+896t^4+\cdots ,
\]
has a unique solution $f\in t\Z[[t]]$ by coefficient recursion, convergent
by the implicit function theorem. Its inverse is $y/A(y)$, so algebraicity
of $f$ would imply algebraicity of $A$. The solution $f$ is nevertheless
differentially algebraic. Substitute $A(y)=y/g(y)$ in the second-order
equation for $A$, then put $y=f(t)$, $g(f(t))=t$ and use
$\dd/\dd y=(1/f')\dd/\dd t$. These substitutions are invertible on the
corresponding meromorphic differential expressions. For example, if the
coefficient of $A''$ is $y(1-16y)$, then the coefficient of $f''$
before clearing denominators is $f^2(1-16f)/(t^2(f')^3)$.
Thus the resulting differential equation is nonzero.
Corollary~\ref{cor:ordinary} excludes every realization of $f$ by
\eqref{ODE} at zero, regardless of the number of auxiliary states.

\subsection{The denominator condition}
Suppose $y$ in \eqref{ODE} has rational data, including the initial state.
Write $D=\partial_t+\sum_i F_i\partial_{y_i}$ and choose a common
polynomial denominator $Q$ with $Q(0,y_*)\ne0$. Enlarge a positive
integer $M$ so that $D$ preserves
$\Z[1/M][t,y,1/Q]$ and evaluation at $(0,y_*)$ takes this ring into
$\Z[1/M]$. Include in $M$ any prescribed finite set of denominator primes of the series. For $p\mid M$ we need a stronger estimate.
Write $D$ as a derivation on polynomials in $t,y$ and one additional
generator $z=1/Q$, using $Dz=-z^2DQ$. For each such $p$ rescale these
generators by a common $p$-power so that their initial values are
$p$-integral. The vector field remains polynomial over $\Q$ in the new
coordinates. Multiplication by a further fixed $p^{c_p}$ makes its
coefficients $p$-integral. Iterating this derivation and evaluating at the
initial state gives, for every coordinate $f$,
\[
 v_p([t^n]f)\geq -c_p n-v_p(n!)-O_p(1).
\]
Since $v_p(n!)\le n/(p-1)$, if $f$ is integral at every prime outside
a fixed finite set, there are positive integers $a,b$ with
$a f(bt)\in\Z[[t]]$. A rational diagonal representation of the rescaled
series gives one for $f$ by scaling a single variable and the numerator.
This proves the consequence stated in the introduction, since the explicit
higher-order equation in \cite{Litt} gives a system \eqref{ODE} on the
initial jet. The open issue is to obtain a period relation, or a different
algebraicity criterion, from the arithmetic hypothesis alone.

\section*{AI use declaration}
OpenAI ChatGPT and Codex (GPT-6) were used throughout this work for
mathematical development, literature searches, writing and revision.
They contributed the cyclic subvariation and weight arguments in
Section~\ref{sec:hodge}, the comparison of nearby fibres in
Section~\ref{sec:torus}, the local monodromy criterion and example in
Section~\ref{sec:linear}, the orbit and propagation arguments in
Sections~\ref{sec:orbit}--\ref{sec:restrict}, and the applications in
Section~\ref{sec:consequences}. They also assisted with proof checks and
typesetting. Parts of the argument have been checked and understood by
a human. The proofs have not been formally verified.

\end{document}